\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={Parity-Dependent Scattering and the Collapse of Giant Read Periods in Lorentz-Covariant Event Ants},pdfauthor={T. daesaka}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf{1}}
\title{Parity-Dependent Scattering and the Collapse of Giant Read Periods in Lorentz-Covariant Event Ants}
\author{T. daesaka}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A collinear Lorentz-covariant event-ant model exhibits an infinite family of giant least read periods for an odd integer parameter $m$. We investigate the complementary even family, with integer boost $c=2\cosh\alpha\ge3$, turn parameter $r=3m$, and initial empty-memory separation $k=M_m+zM_r$, where $M_j=\sinh(j\alpha)/\sinh\alpha$ and $z\ge0$ is any integer. For every even $m\ge8$ other than $12$, we prove that both ants eventually have least read period $r$ and the same timelike translation $M_r U_3$, where $U_j=(\cosh(j\alpha),\sinh(j\alpha))$. Thus the previously established odd-family period $r[1+2\cosh((4m-2)\alpha)]$ does not persist in the ordinary even family. A new half-cycle resonance intercepts the scattering sequence; all possible further interactions reduce to a single Lucas divisibility condition, which holds precisely for $m=4,6,12$ among even $m\ge4$. The case $m=2$ is separately exceptional. We identify the first additional collision for $m=4,6,12$, quantify the finite-parameter results for these exceptions, and prove that a particular repeated long transient observed at $m=12$ cannot persist indefinitely with its companion drift. The ordinary even-family theorem is analytic for unbounded parameters, offsets and time. Exact-integer regression tests are provided.
\end{abstract}

\section{Introduction}
Langton's ant is a deterministic walker interacting with binary memory on a spatial lattice \cite{langton,complexity,symbolic}. In a classical event-ant model, memory is instead propagated by persistent signals in spacetime. The rule uses timelike unit steps and transforms covariantly with its reference frame, but is distinct from quantum cellular automata \cite{arrighi}. Previous work \cite{previous} formulated the collinear model, classified arithmetic resonances and certified a finite parameter grid of large periods. A subsequent analytic proof \cite{odd} established, for every odd $m\ge3$ and all integer boost parameters $c\ge3$, an infinite family of least read periods
\[
 r=3m,\qquad P_{\mathrm C}=r(1+C_{4m-2}),\qquad
 C_j=2\cosh(j\alpha),
\]
at separations $k=M_m+zM_r$ for arbitrary nonnegative integer $z$.

The oddness assumption in that proof was essential to its phase-selection lemma. Extending the period formula to even $m$ is therefore not automatic. Here we show that in the ordinary even family the conclusion is qualitatively different: two initially interacting ants settle into unit-cycle drifts of equal velocity instead of a giant read period. We derive the new phase pair responsible for this change, prove the resulting scattering sequence and reduce the remaining cross-interference to an exact divisibility criterion. This reduces the unsolved part of the original separation family to four even values of $m$, rather than leaving the entire even family open. Our theorem is restricted to the specified collinear event model and separation class. It does not assert a classification of general spatial or non-collinear ants.

\section{Model and theorem}\label{sec:model}
In the timelike plane $\mathbb R^{1,1}$ with metric $-dt^2+dx^2$, choose $\alpha>0$ with $c=2\cosh\alpha\in\Z_{\ge3}$ and define
\[
 U_j=(\cosh(j\alpha),\sinh(j\alpha)),\quad
 \sigma=\sinh\alpha,\quad M_j=\frac{\sinh(j\alpha)}{\sigma},
 \quad C_j=2\cosh(j\alpha).
\]
At an event $(X,g)$ of an ant (position $X$, even frame index $g$), its binary read value is
\begin{equation}\label{eq:read}
 b(X)=\sum_{(Y,f)\ \mathrm{emitted}}
 \ind\{X=Y+hU_{f+r+1}\text{ for some }h\in\Z_{>0}\}\pmod2 .
\end{equation}
The ant emits a signal in its old frame, which contributes at every positive integer hop in direction $U_{g+r+1}$. It then advances by
\begin{equation}\label{eq:update}
 g'=g+2-2rb(X),\qquad X'=X+U_{g'} .
\end{equation}
The parameter $r\ge2$ is integral. Zero is called white and one black. Simultaneous events read the same old memory; their separate emissions are counted separately. Since all hops and moves are future timelike and a unit move advances time by at least one in any inertial frame, chronological construction with a finite number of ants gives a unique trajectory. At any finite time there are only finitely many earlier events. Translation and simultaneous proper orthochronous Lorentz transformation of the initial data and frame vectors preserve the rule. No claim of continuous boost invariance of a fixed integer coordinate lattice is required.

A starts at position zero with frame $0$, and C starts at $kU_{r+1}$ with frame $2r$; initial memory is empty. Write
\[
 P_j=M_jU_{j+1},\qquad D_0=M_rU_{r+1},\qquad
 D_H=M_rU_{r+3},\qquad D_L=M_rU_3 .
\]
A framed read path of period $p$ and translation $D$ repeats its read values and frame indices after $p$ events, with positions translated by $D$. The least read period refers to the binary word, not coordinate-time periods and not periodicity of the entire spacetime memory field.

\begin{theorem}[Ordinary even family]\label{thm:main}
Let $c\ge3$ be any integer, $m\ge8$ be even with $m\ne12$, and $r=3m$. For every integer $z\ge0$ set $k=M_m+zM_r$. From the initialization above, both ants eventually repeat a framed read path with least read period $r$ and common translation
\begin{equation}\label{eq:main}
 \boxed{P_{\mathrm A}=P_{\mathrm C}=3m,\qquad D_{\mathrm A}=D_{\mathrm C}=D_L=M_rU_3.}
\end{equation}
Each period contains one black read and $r-1$ white reads.
\end{theorem}

The proof identifies the transient scatterings also for the remaining even $m$ up to their stated domains. For $m=4,6,12$ it reduces the next physical collision to a positive integral congruence. We first set $z=0$, $k=M_m$, then restore all offsets in Section~\ref{sec:shift}.

\section{Arithmetic phase selection for even parameters}\label{sec:phase}
The recurrence $M_{j+1}=cM_j-M_{j-1}$ with $M_0=0$, $M_1=1$ makes $M_j$ integral. Likewise $C_{j+1}=cC_j-C_{j-1}$ with $C_0=2$, $C_1=c$. In particular, $c\mid M_{2j}$. The following identities follow from the hyperbolic addition formulas:
\begin{align}
 M_{a+b}&=M_aM_{b+1}-M_{a-1}M_b, \qquad M_{2a}=C_aM_a,\\
 P_b-P_a&=M_{b-a}U_{a+b+1}, \qquad \det(U_a,U_b)=\sigma M_{b-a},\\
 C_t^2-(c^2-4)M_t^2&=4.\label{eq:identities}
\end{align}
We use $M_{-a}=-M_a$, $C_{-a}=C_a$ and strong divisibility
\[
 \gcd(M_a,M_b)=M_{\gcd(a,b)}\qquad(a,b\ge0),
\]
with the usual conventions for zero. This is the Lucas-sequence gcd property \cite{mcdaniel}; in the present recurrence it follows by the addition formula and the Euclidean algorithm, since adjacent terms are coprime. For positive indices, $M_{j+1}>2M_j$, $C_j>2M_j$, and $M_{u+v}>M_uM_v$ for $u,v>0$. The last inequality uses $\sigma>1$. If $M_t\mid M_d^2$ for $t>0$, then $t\mid d$: otherwise $\gcd(M_t,M_d)\le M_{\lfloor t/2\rfloor}$, whose square is less than $M_t$. The recurrence gives
\begin{equation}\label{eq:mod}
 M_{r+j}\equiv M_{r+1}M_j,\quad M_{r+1}^2\equiv1,\quad
 M_{2r+j}\equiv M_j\pmod{M_r}.
\end{equation}
In coordinates $(T,Z)=(2t,x/\sigma)$, all vectors considered lie in
$\Lambda_c=\{(T,Z)\in\Z^2:T-cZ\equiv0\pmod2\}$, and $U_j$ has coprime coordinates $(-M_{j-1},M_j)$ in the basis $((T-cZ)/2,Z)$. A lattice vector parallel to $U_j$ thus has an integer coefficient, positive exactly when future directed.

Set $\mathcal H(q)=M_qM_{r-q}$. The identities \eqref{eq:mod} show that this is $r$-periodic modulo $M_r$ and symmetric under $q\mapsto -q$. Consider a receiver and sender of the forms $B+P_a+M_rV$ and $B'+P_l+M_rV'$, respectively, with lattice vectors $V,V'$. Frames are congruent to twice the phase modulo $2r$, and the emission direction is correspondingly congruent in its index to $U_{2l+r+1}$. Translation terms divisible by $M_r$ drop out of the determinant congruence.

\begin{lemma}[Even phase selection]\label{lem:selection}
If the two base classes agree, a necessary condition for an arrival is equality of the phases modulo $r$. If the base classes differ by $kU_{r+1}$, for $m\ge2$ even, $r=3m$, $k=M_m$, write $d=r/2$. The necessary cross-phase types are precisely the following modular possibilities:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Direction & Sender phase & Receiver phase\\
\midrule
C to A & $0$ & $0$\\
C to A & $m$ & $0,2m$\\
C to A & $d$ & $d$\\
A to C & $0$ & $0$\\
A to C & $2m$ & $0,m$\\
A to C & $d$ & $d$\\
\bottomrule
\end{tabular}
\end{center}
These are determinant congruences, not sufficient conditions for physical arrivals.
\end{lemma}
\begin{proof}
For a sender of phase $l$ and receiver of phase $a$, direct use of the determinant identities gives $\mathcal H(a-l)\equiv0$ for equal bases. By \eqref{eq:mod} and the square divisibility property this requires $r\mid a-l$. In the cross case C to A the condition is
\begin{equation}\label{eq:cross}
 \mathcal H(a-l)\equiv kM_{2l}\pmod{M_r},
\end{equation}
and for A to C it is $\mathcal H(l-a)\equiv-kM_{2a}$. Reduction modulo $M_m$ implies $m\mid a-l$. Put
\[
 R=M_r/k=C_m^2-1=C_{2m}+1.
\]
For zero phase difference modulo $r$, $R\mid M_{2l}$. Since $R>M_{r/2}$ and any proper divisor of $r$ is at most $r/2$, strong divisibility implies $r\mid 2l$, or $l\equiv0,d$. The inequality follows directly from $R=C_{2m}+1>C_{3m/2}>M_{3m/2}$.

For the two nonzero differences $\pm m$ modulo $r$, \eqref{eq:cross} reduces to $M_{2l}\equiv M_{2m}\pmod R$. Choose $0\le l<r$ and write $m=2u$. The phase $l=m$ solves the condition. For other phases, use
\[
 M_{2l}-M_{2m}=C_{l+m}M_{l-m}.
\]
Except when $l=5u$, the second factor has gcd with $M_r$ at most $M_m$, because $l-m\ne0$ and $|l-m|<r$ and its gcd index cannot be $r/2$ except at that phase. For $t=l+m$ let $g=\gcd(t,r)$. Then $\gcd(C_t,M_r)$ divides $M_g$ or $M_{2g}$, by $C_t\mid M_{2t}$. Moreover $\gcd(C_t,M_g)\le2$, by \eqref{eq:identities} and $M_g\mid M_t$. If $g\le m$ the gcd is at most $2C_g\le2C_m$; if $g=r$ it is at most $2$. Thus outside $l=u,5u$ the gcd of the product with $M_r$ is at most $2M_mC_m<R$ (the strict inequality uses integral $C_m>2M_m$). The exceptional gcd index $g=r/2$ can occur only at $l=u$ in the stated range.

If $l=u$, the product is $-C_{3u}M_u$. Divisibility by $R=M_{6u}/M_{2u}$ would imply $M_{3u}\mid M_{2u}M_u$, or $C_u^2-1\mid C_u M_u$, contrary to $0<C_uM_u<C_u^2-1$. If $l=5u$, the product is $C_{7u}M_{3u}$; the analogous necessary condition is $C_{3u}\mid M_{2u}C_{7u}$. The integral Lucas polynomial identity $C_{7u}\equiv-C_u\pmod{C_{3u}}$ follows from the recurrence for $C_j$ with boost $C_u$ (the residue of $C_7(x)$ modulo $C_3(x)$ is $-x$). Since $C_{3u}=C_u(C_u^2-3)$, the condition implies $C_u^2-3\mid C_uM_u$. This is impossible since $C_u\ge3$ and $0<C_uM_u<C_u^2-3$. Hence $l=m$ is the sole solution for differences $\pm m$. Reversing signs in the modular equation gives the A-to-C cases. Substitution verifies the listed modular possibilities.
\end{proof}

\begin{lemma}[Isolated drift]\label{lem:isolated}
An isolated ant starting white at the origin in frame zero follows $0^r(10^{r-1})^\infty$ with translation $D_0$ per $r$ reads. The translated and boosted version has the corresponding boosted translation.
\end{lemma}
\begin{proof}
The candidate positions are $P_j+nD_0$ for $0\le j<r$, $n\ge0$. At initial phase zero the frame is zero and the read white; at later phase zero the frame is $2r$ and the read black; the other phases have frame $2j$ and read white. These transitions obey \eqref{eq:update}. By the equal-base part of Lemma~\ref{lem:selection} all same-ant arrivals must be phase-matched, hence differences are parallel to $D_0$. Only the origin ray has that direction. It reaches later phase zero at positive integer hops $nM_r$. This verifies all reads. The same-phase argument uses no parity restriction on $r$.
\end{proof}

\section{The half-cycle scattering}\label{sec:first}
Write $d=r/2$ and introduce the integers
\begin{equation}\label{eq:index}
 S=\frac{M_{2m}}c,\qquad J=\frac{M_{2m-2}}c,\qquad Q=J+C_r,
 \qquad E_1=M_rU_1.
\end{equation}
Use the normalized rest-frame spatial coordinate
$x_b(X)=\det(U_b,X)/\sigma$, so $x_b(U_j)=M_{j-b}$; a positive ray hop has the same sign of spatial displacement as its emitted direction.

\begin{proposition}[First two switches]\label{prop:first}
For every even $m\ge2$ and $k=M_m$, A reads white at $X_1=D_0$ instead of its isolated black. Its next deviation from the higher-drift isolated path is a black at
\begin{equation}\label{eq:xa}
 X_A=P_d+S D_H
\end{equation}
in frame $r$. C retains its ordinary candidate through these events. The incoming ray at $X_A$ has C sender phase $d$, ordinary cycle $J$, and positive hop $M_{2m}$.
\end{proposition}
\begin{proof}
Take the ordinary candidates $P_a+nD_0$ for A and $kU_{r+1}+P_l+pD_0$ for C, with $0\le a,l<r$ and $n,p\ge0$. In C phase zero the frame is $2r$ from its first event; its black reads are supplied by the initial origin ray of A. In the same-phase cross cases $0$ and $d$, nonstationary emission directions are not parallel to the difference along $D_0$. For C phase $m$ to A phase zero the difference is $(n-p-1)D_0+kU_{5m+1}$, by $P_{2m}=P_m+kU_{r+1}$ and $D_0-P_{2m}=kU_{5m+1}$. Thus the first arrival occurs at $n=1,p=0$, with hop $k$. Its XOR with the origin ray makes A white at $X_1$. The C phase $m$ to A phase $2m$ difference is along $D_0$, so no positive hop exists. For A phase $2m$ to C phase $m$ the difference is also along $D_0$; for receiver phase zero it is $-P_m+(p-n)D_0$, whose parallelism requires
$(p-n)M_{4m}=M_{4m}-M_{2m}$, impossible for integral $p-n$. Equal-base self-rays obey Lemma~\ref{lem:isolated}. All ordinary reads before the switch are thereby established.

The white at $X_1=P_r$ completes a cycle of $r$ whites from A's seed $P_1$ in frame two. The high isolated candidate has phase points $P_a+nD_H$, $1\le a\le r$, $n\ge1$. Its phase one has frame $2r+2$ and reads black; the other phases have frame $2a$ and read white. The initial seed $P_1$ supplies the high blacks. In the old drift frame its spatial coordinate is
\[
 x_{r+1}(P_a+nD_H)=nM_rc+M_aM_{a-r}>0 .
\]
Indeed $-M_aM_{a-r}\le(\cosh(r\alpha)-1)/(2\sigma^2)<M_rc$. All high-candidate emitted directions point right in the old frame, while ordinary C lies at $x_{r+1}\le0$. The origin stationary ray cannot reach the high A points. Prior nonstationary A emissions from $P_1$ onward are those of the high isolated path. Thus only C-to-A cross arrivals can disrupt this stage.

The old $l=m$ pair with $a=2m$ or $r$ requires $nM_{2m-2}=pM_{2m}$, whose first positive solution in $n$ is $n=S,p=J$ by strong divisibility. The phase-zero sender to phase $r$ requires the positive integer hop $nc/C_r$, hence $n\ge C_r/c>S$. For the new half-cycle pair $l=a=d$ the difference is $nD_H-pD_0-kU_{r+1}$, and its determinant gives
\begin{equation}\label{eq:halfcond}
 nM_{r-2}=pM_r+k.
\end{equation}
The identities
\begin{align}
 SD_H-JD_0&=M_rU_{5m+1},\\
 M_rU_{5m+1}-kU_{r+1}&=M_{2m}U_{2r+1}
\end{align}
verify the solution $n=S,p=J$ and the positive integer hop $M_{2m}$. Since $\gcd(M_{r-2},M_r)=M_2=c$, every solution in $n$ lies in the congruence class $S$ modulo $M_r/c$. As $0<S<M_r/c$, this is the earliest positive $n$. The phase $d=3m/2$ precedes $2m$ in that high cycle. No other cross type remains. Chronological uniqueness establishes \eqref{eq:xa} as the first additional black of A.
\end{proof}

\section{The common low-drift candidates}\label{sec:low}
In this section assume $m\ge4$ is even. The case $m=2$ is excluded because the cross-sender phase $-m$ then coincides with the special low-anchor phase $-d+1$, and a second resonance also appears. Define
\begin{equation}\label{eq:base}
 B_A=SD_H+E_1,\qquad B_C=kU_{r+1}+QD_0+E_1 .
\end{equation}
As $P_d-P_{-d}=E_1$, the black $X_A=B_A+P_{-d}$ of Proposition~\ref{prop:first} is followed by the candidate low path
\begin{equation}\label{eq:lowA}
 A(a,n)=B_A+P_a+nD_L,\qquad -d+1\le a\le d,\quad n\ge0 .
\end{equation}
For $n=0$ all the reads are white with frame $2a$. For $n\ge1$ the first phase $a=-d+1$ reads black in frame $r+2$, and all other phases read white in frame $2a$. This is an isolated candidate from its first low seed. A frame-$r$ black indeed gives next frame $2-r$; after the specified $r$ whites the next frame is $r+2$. The boosted form of Lemma~\ref{lem:isolated} supplies its intrinsic black reads.

C is to continue the old ordinary path until its phase $d$ at cycle $Q$, namely
\begin{equation}\label{eq:xc}
 X_C=kU_{r+1}+P_d+QD_0=B_C+P_{-d}
\end{equation}
in frame $r$, at which it is to read black. Its new candidate is
\begin{equation}\label{eq:lowC}
 C(a,n)=B_C+P_a+nD_L,\qquad -d+1\le a\le d,\quad n\ge0
\end{equation}
with the same bits and frames as \eqref{eq:lowA}. C old ordinary cycle indices $p$ end at $Q$ for phases $l\le d$ and at $Q-1$ for $l>d$. The source at $X_C$ belongs to this old prefix. The source at $X_A$ belongs to A's high prefix, whose cycle indices $v$ satisfy $v\le S$ (strict when the phase exceeds $d$). We call these paths candidates until all ray classes have been accounted for.

\begin{lemma}[Self-rays and old sources]\label{lem:selfold}
The only intrinsic arrivals within either proposed low path are those from its initial phase $-d+1$ to subsequent copies of that phase, at hop $nM_r$. No old A source reaches the proposed low A path, and no old C source reaches the proposed low C path.
\end{lemma}
\begin{proof}
For the low paths, the equal-base selection requires the same phase, with position difference $(n-v)D_L$. Only the first low seed emits along $U_3$, and it reaches subsequent high-frame copies at positive integer hops $nM_r$. The other phases, including the subsequent high-frame seed phase, emit in directions of index strictly larger than three.

For the old A sources $P_b+vD_H$ with $1\le b\le r$, include the initial segment by taking $v=0$. In the phase-matched case $a=b\ge1$ the displacement is
\[
 (S-v)D_H+E_1+nD_L,
\]
with rapidity index strictly less than $r+3$, while the old emitted direction has index at least $r+3$. If $a\le0$, $b=a+r$ and the displacement is the same vector minus $M_rU_{2a+r+1}$. The old emission index is $2a+3r+1$ (this range of $b$ does not contain the exceptional high phase one). Its determinant with the difference, divided by $\sigma M_r$, equals
\[
 (S-v)M_{2a+2r-2}+nM_{2a+3r-2}+M_{2a+3r}-M_{2r}>0 .
\]
Here $2a+3r\ge2r+2$, so the difference cannot be parallel to that ray. For the initial A-origin stationary source, phase selection leaves only $a=0$; the normalized determinant with its direction $U_{r+1}$ is $M_r+nM_{r-2}-Sc>0$, using $Sc=M_{2m}<M_r$.

For the old C sources the same argument replaces $(S-v)D_H$ by $(Q-p)D_0$. All coefficients remain nonnegative and the corresponding first determinant term is $(Q-p)M_{2a+2r}$. The zero ordinary C phase is exceptional in its emission $U_{3r+1}$, but the corresponding matched displacement $(Q-p)D_0+E_1+nD_L$ has index at most $r+1$. This excludes all old self-rays, including the two cut-boundary emissions.
\end{proof}

\begin{lemma}[Third switch and old cross-rays]\label{lem:third}
Old C sources cannot reach the proposed low A path. Exactly one new A ray reaches the old C prefix, from $B_A+P_d$ to $X_C$ at positive hop $M_r-M_{2m}$. Old A sources cannot reach the proposed low C path.
\end{lemma}
\begin{proof}
Work in the old rest frame $x=x_{r+1}$. By \eqref{eq:base},
\begin{equation}\label{eq:oldcoords}
 x(B_A)=M_r(M_{2m}-M_r),\qquad
 x(B_C)=-M_r^2,\qquad x(D_L)=-M_rM_{r-2}.
\end{equation}
For old C to new A, the possible phase pairs from Lemma~\ref{lem:selection} are $m\to0,-m$, $0\to0$, and $d\to d$, where phases are represented in the new range. The displacement in $x$ is $M_r(M_{2m}-M_r-nM_{r-2})$ for the two same-phase pairs, and for $m\to -m$ and $m\to0$ it has respectively the extra terms $M_r M_{2m}$ and $kM_{2m}$. All are strictly negative since $M_r>2M_{2m}$ and $k<M_r$. Old ordinary C emissions point right, so none of these arrivals is possible.

For new A to old C the possible phase pairs are $0\to0$, $-m\to0,m$, and $d\to d$. For phase zero the source is strictly to the left of the receiver in $x$ but the emitted direction $U_{r+1}$ is stationary. For $-m\to0,m$, the emitted direction $U_{m+1}$ points left. The spatial displacement to phase $m$ is at least $M_r(M_r-2M_{2m})>0$; to phase zero it is also positive, since $kM_{4m}=(M_r-k)M_{2m}$. Neither arrival is possible. For the half-cycle pair $d\to d$, put $V_d=U_{2r+1}$. The difference to a C old cycle $p$ is
\[
 (k+pM_r)U_{r+1}-SD_H-E_1-nD_L .
\]
Parallelism with $V_d$ gives $p=Q+nM_{2r-2}/M_r$. Since $p\le Q$ and $n\ge0$, the only possibility is $n=0$, $p=Q$. Substituting the identities from Proposition~\ref{prop:first} and $C_rU_{r+1}=U_1+U_{2r+1}$ gives precisely $(M_r-M_{2m})V_d$. Thus $X_C$ is later than its physical sender and reads black after a single external ray. No other new A ray reaches the old C prefix.

For old A to new C the allowed receiver phases are $0,m,d$, all with $x(P_a)\le0$. Thus \eqref{eq:oldcoords} gives their coordinates at most $-M_r^2$. The old A high coordinates are positive, and the initial A phase points have $x(P_b)>-M_r$ from $M_bM_{r-b}<M_r$ for internal phases (the endpoints have zero coordinate). Old A emissions are rightward or stationary in this frame. Hence old A cannot reach new C. The new C path follows a physical arrival from an A source later than the end of A's high prefix, so no new C emission can reach A's earlier prefix.
\end{proof}

\begin{lemma}[No return from new C to new A]\label{lem:oneway}
There is no ray from \eqref{eq:lowC} to \eqref{eq:lowA}.
\end{lemma}
\begin{proof}
Let
\begin{equation}\label{eq:F}
 F=B_C-B_A=E_1+(M_r-M_{2m})V_d .
\end{equation}
In the low rest frame,
\[
 x_3(F)=-cM_r+(M_r-M_{2m})M_{2r-2}>M_r+1 .
\]
For the inequality use $M_r>2M_{2m}$, $r\ge12$ and $M_{2r-2}>2(c+2)$. For $-d+1\le a\le d$, $x_3(P_a)=M_aM_{a-2}$ is at least $-1$ and strictly less than $M_r$, by $M_uM_v<M_{u+v}$ on positive indices and the phase range. Since $x_3(D_L)=0$, every new C point lies strictly to the right of every new A point. All new C emissions have direction index at least three. None can travel left in this rest frame, proving the assertion.
\end{proof}

Lemmas~\ref{lem:selfold}--\ref{lem:oneway} verify the candidate read histories up to any possible remaining new A-to-new C arrival. They establish the third physical switch at $X_C$ independently of later arrivals, because $X_C$ precedes the first point of the new C path. In particular the low A prefix is established through the source of the switch, and the proposed paths can first fail only by an additional ray to new C. The proof uses time-directed signals, so a later deviation cannot change an earlier read.

\section{An exact criterion for further scattering}\label{sec:criterion}
A displacement from a new A sender of phase $a$, cycle $p$ to a new C receiver of phase $l$, cycle $n$ is
\begin{equation}\label{eq:lowdiff}
 F+P_l-P_a+(n-p)D_L .
\end{equation}
The phase selection leaves only $d\to d$, $0\to0$ and $-m\to0,m$. For $m\ge4$ none of the three sender phases equals the low anchor $-d+1$; thus the emission directions are the same for the first and later cycles.

\begin{proposition}[Residual resonance]\label{prop:residual}
For even $m\ge4$, all possible additional arrivals on the two low paths are from A phase $-m$ to C phase zero or $m$. Parallelism for these pairs holds if and only if
\begin{equation}\label{eq:divis}
 M_{m-2}\mid M_{5m}-M_{4m}-M_m .
\end{equation}
If \eqref{eq:divis} holds, the first additional physical arrival occurs at C phase zero, cycle
\begin{equation}\label{eq:N}
 N=\frac{M_{5m}-M_{4m}-M_m}{M_{m-2}},
\end{equation}
from the initial A low phase $-m$.
\end{proposition}
\begin{proof}
Take the determinant of \eqref{eq:lowdiff} with the emitted direction. For $d\to d$ it requires
$(n-p)M_{2r-2}=-M_{2r}$. Its gcd is $\gcd(M_{2r-2},M_{2r})=c<M_{2r-2}$, so there is no integer solution. For $0\to0$ the condition is $(n-p)M_{r-2}=-M_{2m}$, impossible since $m>2$. (For $m=2$ the latter equation admits the integer difference $-1$.)

For the remaining pairs the direction is $U_{m+1}$. In both cases
$\det(P_l-P_{-m},U_{m+1})/\sigma=kM_{2m}$; indeed the difference between the two receivers is $P_m=kU_{m+1}$. Also $\det(F,U_{m+1})/\sigma=M_r k-(M_r-M_{2m})M_{5m}$. Dividing by $M_r$ and using $M_{5m}+M_m=C_{2m}M_r$, we get
\[
 (n-p)M_{m-2}=M_{5m}-M_{4m}-M_m .
\]
This gives the claimed arithmetic criterion. When it holds the smallest possible nonnegative receiver cycle is $n=N>0$ at sender $p=0$. The displacement for receiver phase zero has $x_3>0$ by Lemma~\ref{lem:oneway}'s strict separation estimate; the emitted vector has $x_3(U_{m+1})>0$. Its lattice coefficient is therefore a positive integer. Phase zero precedes phase $m$ in that cycle. The earlier read histories are exact by the preceding lemmas and the exclusions just proved. Consequently this is a physical arrival that flips a proposed white at phase zero to black.
\end{proof}

\begin{theorem}[Finite exceptional set]\label{thm:divis}
For every integer $c\ge3$ and even $m\ge4$, condition \eqref{eq:divis} holds precisely for $m\in\{4,6,12\}$.
\end{theorem}
\begin{proof}
Set $t=m-2=2e$ and $q=M_{t+1}$. Write $H=M_{5m}-M_{4m}-M_m$. By \eqref{eq:mod} with modulus $M_t$,
\begin{equation}
 H\equiv q(M_{10}-M_2)-M_8=M_4(qC_6-C_4)\pmod{M_t}.
\end{equation}
Since $C_e\mid M_t$ and $q=C_e M_{e+1}-1$, condition \eqref{eq:divis} implies
\[
 C_e\mid M_4(C_6+C_4)=cM_4C_5=M_{10}+M_8-c .
\]
The positive right-hand side is less than $2M_{10}<C_{10}$. For $e\ge10$ ($m\ge22$), $C_e\ge C_{10}$, which rules out divisibility.

For the finitely many $4\le m\le20$, the recurrence identities $M_{t+j}\equiv qM_j$, $M_{t-j}\equiv-qM_j$, and $q^2\equiv1$ give the following representatives of the residue of $H$, valid as integral identities in the boost parameter:
\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
$m$ & Representative modulo $M_{m-2}$\\
\midrule
4 & $0$\\
6 & $0$\\
8 & $3M_4$\\
10 & $M_6+M_2$\\
12 & $0$\\
14 & $M_{10}-M_8-M_2$\\
16 & $M_{12}-M_8-M_4$\\
18 & $M_{14}-M_8-M_6$\\
20 & $M_{16}-2M_8$\\
\bottomrule
\end{tabular}
\end{center}
For instance, at $t=6$ one obtains $M_{10}\equiv qM_4$, $M_8\equiv qM_2$, and $qM_2\equiv-M_4$; thus $q(M_{10}-M_2)-M_8\equiv3M_4$. Each nonzero representative in the table is strictly positive and less than $M_{m-2}$ by $M_{j+1}>2M_j$. The zero representatives establish divisibility for the three stated values, with no exception at any integer $c\ge3$.
\end{proof}

\paragraph{Conclusion for $z=0$.}
In the ordinary even family Theorem~\ref{thm:divis} rules out the last candidate arrival. Sections~\ref{sec:first}--\ref{sec:criterion} exclude all other extraneous signals and verify the required intrinsic reads, throughout both prefixes and both infinite low paths. Their updates obey \eqref{eq:update}, so uniqueness proves the proposed paths for all events. Each period has exactly one black read and length $r$; hence the least read period is $r$. Their translations are $D_L$. For later use the principal transient positions are summarized in Table~\ref{tab:transient}.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll p{5.0cm}@{}}
\toprule
Event & Ant & Position at $z=0$ & Actual read and effect\\
\midrule
$X_1$ & A & $D_0$ & White: two rays cancel, higher drift begins\\
$X_A$ & A & $P_d+SD_H$ & Black at frame $r$: lower drift begins\\
$X_C$ & C & $kU_{r+1}+P_d+QD_0$ & Black at frame $r$: lower drift begins\\
$T$ & C & $B_C+ND_L$ & Further black at frame zero, only for $m=4,6,12$ in the domain $m\ge4$\\
\bottomrule
\end{tabular}
\caption{Physical switches. The indices $S,J,Q$ are in \eqref{eq:index}, the base $B_C$ in \eqref{eq:base}, and $N$ in \eqref{eq:N}. The event $T$ is not part of the ordinary even path.}
\label{tab:transient}
\end{table}

\section{Arbitrarily many prepended cycles}\label{sec:shift}
\begin{proposition}[Offset extension]\label{prop:offset}
For every nonnegative integer $z$, replacing $k=M_m$ by $k+zM_r$ produces the same eventual ordinary-even paths, up to common translation and the prepended A reads. The analytic claims for the first two switches in every even $m\ge2$ and the next switches for $m\ge4$ also extend to these offsets.
\end{proposition}
\begin{proof}
For $z>0$, shift the origin to $zD_0$. Before this shifted event only A has started, and follows the isolated drift. At the new origin A reads black in frame $2r$, yielding the same next position and frame two as the frame-zero white at the original origin of the base case. C begins later at the translated position $kU_{r+1}$. The original origin stationary ray is replaced by that emitted from $-zD_0$; its set of future hits after the shifted origin is identical (the hop index increases by $zM_r$). The extra nonstationary rays form a subset of the following infinite overcover:
\begin{align}
 E_0 &: -\ell D_0,\quad \ell\ge0,\quad\text{direction }U_{3r+1},\\
 E_j &: P_j-\ell D_0,\quad 1\le j<r,\quad\ell\ge1,
 \quad\text{direction }U_{2j+r+1}.
\end{align}
The actual set is finite, but the following exclusions require no bound on $\ell$.

For ordinary A receivers the equal-phase condition gives differences parallel to $D_0$, including the shifted origin, and none of the extra directions is parallel. For high A receivers, phase matching gives $\ell D_0+nD_H$ for $E_j$ and $(\ell+1)D_0+nD_H$ for $E_0$, interpreted at phase $r$. Their directions lie strictly below the emitted direction, since the $D_0$ coefficient is positive and the high direction has index $r+3$.

For ordinary C recipients the only additional pairs permitted by Lemma~\ref{lem:selection} are the same half-phase pair, phase zero to phase zero, and phase $2m$ to zero or $m$. Equal or paired phases have differences parallel to $D_0$, and the phase $2m$ to zero condition from Proposition~\ref{prop:first} remains impossible when the integer cycle difference is shifted by $\ell$. Thus no new initial scattering is introduced.

For new A recipients in \eqref{eq:lowA}, use the old-A exclusion in Lemma~\ref{lem:selfold} applied to the initial phase source and add $\ell D_0$ to its displacement. For phase zero interpreted as old phase $r$ one instead adds $(\ell+1)D_0$. For $a\ge1$ the direction bound is unchanged. For $a\le0$ the determinant positivity is only strengthened: the added vector has index $r+1$ below the old emission index $2a+3r+1$. For new C recipients, the exclusion in Lemma~\ref{lem:third} is in the old drift rest frame, so translating any old source backward along $D_0$ leaves its spatial coordinate unchanged. This eliminates every additional ray on the infinite overcover up to the verified paths. For $m=2$ only the first two switches are claimed, for which the ordinary and high exclusions already suffice.

Consequently neither the initial shifted-origin read nor any subsequent read of the proved candidate geometry receives an unaccounted ray. The stationary replacement and the preperiod argument preserve the entire proved future by chronological uniqueness. This completes Theorem~\ref{thm:main}, including its unbounded offset parameter.
\end{proof}

\section{Exceptional parameters and a long transient}\label{sec:exceptions}
Theorem~\ref{thm:divis} is an exact arithmetic classification of the failure of the common low-drift paths, not a complete classification of all future behavior of the exceptional values. Proposition~\ref{prop:residual} determines the framed configuration of the first subsequent black at $T$ for $m=4,6,12$, for arbitrary integer $c\ge3$ and all separation shifts. The $m=2$ phase-zero resonance and special anchor require a separate treatment. In this section we distinguish finite-parameter infinite-time certificates from finite-event evidence.
 
\subsection{Separated drifts at \texorpdfstring{$m=4,6$}{m=4,6} on a finite boost grid}
For each $c=3,\ldots,12$ and $m=4,6$, exact integer jump calculations and the resulting prefix/tail certificates give eventual least read periods $r$ for both ants and translations $M_rU_3$ for A and $M_rU_{-25}$ ($m=4$) or $M_rU_{-39}$ ($m=6$) for C. The verification checks the read parity on the entire compressed finite prefix and on both infinite simple tails, the geometry of the framed updates, and absence of hits from the offset overcover. Thus each of these 20 parameter pairs covers every nonnegative integer $z$. The certificates were generated and rechecked using the same JavaScript BigInt engine; they are not independent implementations of those exceptional tails. A proof uniform in $c$ for the subsequent dynamics of $m=4,6$ is not established in this article.

\subsection{A repeated finite macrostructure at \texorpdfstring{$m=12$}{m=12}}
At $m=12$ and $r=36$, the first additional black of C is at $T$ in frame zero. The integer jump runs exhibit intervals between such blacks with
\begin{equation}\label{eq:transient12}
 L=C_6,\qquad P_*=36(1+C_6),\qquad
 G_*=M_{36}(U_{-35}+C_6U_{-33}).
\end{equation}
The observed candidate is the following: after the terminal black, the first $r$ reads are white with successive frames $2-2r,4-2r,\ldots,0$. It then follows the higher drift for $L$ blocks of $r$ reads, reading black at the first phase of each high block and white elsewhere, except for a black terminal at the last phase. The candidate binary word is therefore $0^r(10^{r-1})^{L-1}10^{r-2}1$. Translation and frame recurrence follow from the unit-step sums: the low block has translation $M_r U_{1-r}$, the high block $M_r U_{3-r}$. In the observed intervals the companion A stays on its low path. Table~\ref{tab:repeats} records the exact finite intervals checked for each boost. The reconstruction uses the saved compressed jump histories and verifies the accumulated read parity by integer ray-family tests; the number of checked intervals is deliberately finite, not an infinite-time certificate.
\begin{table}[htbp]
\centering
\begin{tabular}{@{}rrrr@{}}
\toprule
$c$ & $C_6$ & $P_*$ & Verified intervals\\
\midrule
3 & 322 & 11,628 & 5\\
4 & 2,702 & 97,308 & 4\\
5 & 12,098 & 435,564 & 4\\
6 & 39,202 & 1,411,308 & 4\\
7 & 103,682 & 3,732,588 & 4\\
8 & 238,142 & 8,573,148 & 4\\
9 & 492,802 & 17,740,908 & 4\\
10 & 940,898 & 33,872,364 & 4\\
11 & 1,684,802 & 60,652,908 & 4\\
12 & 2,862,862 & 103,063,068 & 4\\
\midrule
Total & & & 41\\
\bottomrule
\end{tabular}
\caption{Finite validated candidate macro-intervals for $m=12$, $z=0$. Here $P_*$ counts reads between terminals; it is not a claimed least eventual period.}
\label{tab:repeats}
\end{table}

\begin{proposition}[Obstruction to the repeated macrostructure]\label{prop:obstruction}
For any integer $c\ge3$, the particular candidate described by \eqref{eq:transient12} cannot repeat forever after $T$ while A keeps its low drift \eqref{eq:lowA}.
\end{proposition}
\begin{proof}
Let
\[
 D'_0=M_rU_{1-r},\qquad D'_H=M_rU_{3-r},\qquad
 G_*=D'_0+LD'_H.
\]
Represent a proposed C event after $T$ by a macroperiod index $i\ge0$, a block index $a$ with $0\le a\le L$, and a phase $j$ with $1\le j\le r$. After a boost of frame index $2r$, the corresponding geometry has the standard representation $T'+iG'+P_j+aD_H$ with $G'=D_0+LD_H$, by the block-sum identities. The same-base phase selection therefore requires every possible ray between proposed macro-events to join equal phases. Returning to the original frame, the displacement between equal phases in macroperiods $i$ and $i'$ is
\[
 (i-i')D'_0+\big((i-i')L+a-b\big)D'_H ,
\]
where $b$ is the source block index. For an earlier source macroperiod $i'<i$, both coefficients are nonnegative, the first strictly positive, since $0\le a,b\le L$. The vector has rapidity index in $[1-r,3-r)$, strictly below every proposed emission index, whose minimum is $3-r$. Hence no inter-macroperiod ray can arrive. Later macroperiods cannot emit into the past. Within a macroperiod, the matched displacement is $(a-b)D'_H$; only the first low anchor (phase one at block zero) emits along $D'_H$, and hence supplies precisely the high phase-one blacks, not the terminal black. This is the same-phase argument underlying the macroperiod self-memory exclusion in \cite{odd}, stated here in the shifted frame.

The terminal black must therefore be supplied by an external arrival. In the $U_3$ rest frame, the translation $G_*$ has strictly negative spatial coordinate. Thus the proposed successive C terminals have $x_3\to-\infty$. But all pre-$T$ sources of either ant form a finite history; their emitted directions have index at least three, by the previously verified ordinary, high and low segments. The emission at $T$ itself has direction index $r+1$ and shares that bound. The future A low path has spatial coordinates bounded below in this frame, and all its rays have index at least three. Consequently these sources have a common finite spatial lower bound, which their positive hops cannot cross to the left. Sufficiently late proposed terminals cannot be reached by any of them. Self-memory within the repeated candidate cannot supply a terminal black either. Chronological uniqueness therefore rules out the proposed infinite joint pattern. The conclusion includes any fixed nonnegative offset (which adds only a finite prefix); it does not preclude a different eventual macrostructure following later scatterings.
\end{proof}
 
\subsection{Decreasing positive-hop budget}
In the first additional collision of Proposition~\ref{prop:residual} put $m=12$:
\[
 S_0=B_A+P_{-12},\qquad T=S_0+h_0U_{13},\qquad h_0\in\Z_{>0}.
\]
For the proposed macrostructure the translation has the exact decomposition
\begin{equation}\label{eq:sync}
 G_*=a_* D_L+b_*U_{13},\qquad
 \begin{aligned}
 a_*&=\frac{M_{48}+C_6M_{46}}{M_{10}}>0,\\
 b_*&=-\frac{M_{36}(M_{38}+C_6M_{36})}{M_{10}}<0.
 \end{aligned}
\end{equation}
These formulas follow by taking determinants with $U_{13}$ and $D_L$. Integrality follows from the sequence congruences: reducing the numerators (prior to multiplication by $M_{36}$ in the second) modulo $M_{10}$ uses
$M_8+C_6M_6=M_8+M_{12}\equiv0\pmod{M_{10}}$, with an additional factor $M_{11}$ for the second. If the $i$th proposed terminal is reached from the same A phase-family $-12$, its sender must be $S_0+i a_*D_L$ and its hop length must be $h_0+i b_*$, by linear independence of $D_L$ and $U_{13}$. Thus there are no more than
\begin{equation}\label{eq:budget}
 1+\left\lfloor\frac{h_0-1}{-b_*}\right\rfloor
\end{equation}
nonnegative indices with an admissible arrival from that phase family. For $c=3$ this number is $494\,483\,819\,129$. This is a bound on the number of candidate synchronized terminals supplied by that family, \emph{not} a lower bound on the duration of the transient, nor an upper bound on every conceivable pattern of later arrivals. Other rays may cause an earlier deviation, or an eventual different pattern. Proposition~\ref{prop:obstruction} eliminates the infinite joint candidate even if other sources occasionally supply its terminal. The actual duration and subsequent dynamics are not determined in this article.

\section{Exact-integer regression checks}
The analytic proof of the ordinary even theorem uses only the sequence identities, phase and direction exclusions, and causal uniqueness; it does not require a finite grid calculation. Nevertheless, an independent Python implementation using exact integer coordinates and a two-index linear Diophantine ray solver was used to regress the phase-selection and low-candidate predictions on $c=3,\ldots,12$, even $m=2,4,\ldots,24$ (120 pairs). The code differs from the preceding JavaScript intersection engine. For a receiver family $X+nD$ and sender family $Y+pE$, the determinant with the emitted direction $V$ generates one linear Diophantine equation in $n,p$. Nonnegative ranges, positive hop and lattice integrality are checked exactly. The earliest admissible receiver index and a corresponding source index are compared with the predicted family pairs. The offset tests use the unbounded overcover of Proposition~\ref{prop:offset}. In the exceptional cases the proposed low candidate after its predicted break is hypothetical; verification of that candidate's first conflicting family is not certification of its future motion.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lr@{}}
\toprule
Check & Count\\
\midrule
Cross-phase determinant tests & 468,000\\
Receiver--emitter family pairs & 11,531,640\\
Extra offset ray-family pairs & 1,642,680\\
\midrule
Total & 13,642,320\\
\bottomrule
\end{tabular}
\caption{Exact-integer regression checks for the even candidate. Family tests count compressed ray interactions, not individual time steps. All 120 cases agree with the predictions of the candidate calculation, including the 40 exceptional cases whose later dynamics are not certified by this audit.}
\label{tab:audit}
\end{table}
All tests agreed; 80 pairs fall in the ordinary even family and 40 in the four exceptional cases. The nine finite remainder identities in Theorem~\ref{thm:divis} were also verified symbolically by polynomial recurrence and monic polynomial division over $\Z[c]$. The attached archive includes exact outputs, the 20 finite-parameter infinite-time certificates of Section~\ref{sec:exceptions}, the 41 finite recurrence intervals at $m=12$, and the exploratory $m=2$ logs. Neither the finite grid nor the shared JavaScript verifier substitutes for a general analytic proof of the exceptional post-switch motion.

\section{Discussion}
The comparison with \cite{odd} identifies a parity-sensitive mechanism: the even family adds a half-cycle resonance which intercepts the high trajectory before the odd-family second scattering. The subsequent two low candidates admit a complete reduction of all remaining arrivals to a single divisibility criterion. The ordinary even part has now been resolved for all integer boosts, all nonnegative offsets in the same separation class, and all time. For the odd part the prior result is a genuine permanent giant read period; the large repeated interval of the $m=12$ example is of a different character and should not be conflated with that theorem.

Open directions include a uniform proof of the final motions at $m=4,6$, the exact finite-repeat lifetime and final scattering at $m=12$, the exceptional $m=2$ trajectories, and a classification for arbitrary $r$ and $k$ beyond the present family. Higher multiplicity and non-collinear models in $3+1$ dimensions are also outside our scope. The theorem does not assert a general classification of even turn parameters $r$ at other separation offsets, nor periodicity of the full memory field. The new result is a separate analytic sequel; it does not require or change the earlier finite-parameter or odd-family manuscripts.

\paragraph{Data and code availability.}
The accompanying supplementary archive contains the exact-integer Python candidate audit, polynomial remainder check, JavaScript verifier and saved certificates for the exceptional grid and finite macro-intervals. The analytic ordinary-even theorem is fully described in this manuscript and does not depend on execution of these scripts. The paper-specific verification archive is available at \url{https://github.com/daesaka/langton-even-parity-verification}.

\paragraph{AI assistance.}
The human contributor directed the investigation and manuscript preparation. Generative AI (ChatGPT) was used extensively in derivation, implementation, verification and drafting, and the text is primarily AI-generated. No external peer review, independent human verification, or proof-assistant formalization is claimed.

\end{document}